\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidability of arithmeticity for Zariski-dense subgroups of SL6(Z)},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\gp}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Undecidability of arithmeticity for\\ Zariski-dense subgroups of $\SL_6(\Z)$}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
No algorithm decides whether a Zariski-dense subgroup of $\mathrm{SL}_6(\mathbb Z)$ given by generators has finite index. We prove this for tuples of one fixed length, giving a negative answer to a question of Detinko. There is a fixed finite-index subgroup $\Delta$ such that every group in the reduction lies in $\Delta$ and maps onto every finite quotient of $\Delta$. Each group either equals $\Delta$ or is isomorphic to the free product of a fixed group and a free group of rank five. Membership of one fixed transvection distinguishes the two cases. The construction encodes membership in a Mihailova subgroup by conjugating five transvections separately. Two symmetric squares give a sum of squares that controls all reduced words in the infinite-index case. We also obtain a fixed Zariski-dense thin subgroup of $\mathrm{SL}_6(\mathbb Z)$ with undecidable membership problem. Both undecidability results extend to every fixed dimension $d\ge 6$.
\end{abstract}

\section{Introduction}

Let $G=\SL_6(\Z)$. A subgroup of $G$ that is Zariski dense in $\SL_6(\C)$ is
\emph{arithmetic} if it has finite index in $G$ and \emph{thin} otherwise.
Detinko asked whether one can decide between these alternatives from
generators in an irreducible arithmetic lattice
\cite[Question~5.2]{BIRS}, \cite[Problem~5.3]{ICERM}.
The distinction between a product lattice and a single special linear
group matters here. As the problem lists point out, the finite-index
problem is decidable in $\SL_2(\Z)$ and undecidable in
$\SL_2(\Z)\times\SL_2(\Z)$. Embedding the product by diagonal blocks
leaves every subgroup in a proper algebraic subgroup of the larger
special linear group.

\begin{theorem}\label{thm:main}
There is an integer $k$ for which no algorithm decides, given a tuple
in $G^k$ promised to generate a Zariski-dense subgroup, whether that
subgroup has finite index in $G$.
\end{theorem}

We prove a more precise statement. A subgroup of $\Delta$ is
\emph{profinitely dense} in $\Delta$ if its image in each finite
quotient of $\Delta$ is the whole quotient.

\begin{theorem}\label{thm:family}
There are an integer $k$, a fixed finite-index subgroup $\Delta\le G$, a fixed finitely
generated group $H$, a fixed finitely presented group $Q$ with
unsolvable word problem, and a computable map from words $w$ in the
generators of $Q$ to tuples in $\Delta^k$ with the following properties.
The group $\Gamma_w$ generated by the tuple is profinitely dense in
$\Delta$ and Zariski dense in $\SL_6(\C)$. Moreover,
\[
\begin{aligned}
 w=1\text{ in } Q &\quad\Longrightarrow\quad \Gamma_w=\Delta,\\
 w\ne 1\text{ in } Q &\quad\Longrightarrow\quad
 \Gamma_w\cong H*F_5,\qquad [G:\Gamma_w]=\infty,
\end{aligned}
\]
where $F_5$ is free of rank five. All but four entries of the tuple
are fixed. The four varying entries are conjugates of fixed transvections.
\end{theorem}

An algorithm as in Theorem~\ref{thm:main} would thus solve the word
problem of $Q$. In addition, one can fix the subgroup and vary the element
in a membership test.

\begin{corollary}\label{cor:membership}
Some fixed finitely generated thin subgroup $\Lambda$ of $G$ has
undecidable membership problem, even for target matrices in $\Delta$.
\end{corollary}

This gives an example in $\SL_6(\Z)$ for \cite[Problem~5.5]{ICERM}.
The earlier list \cite[Fact~5.4]{BIRS} already states existence in an
irreducible arithmetic group and discusses a route through orthogonal
groups. The example here uses the same matrices as the arithmeticity
reduction. Section~\ref{sec:higher} extends both results to all $d\ge6$.

\paragraph{Arithmetic closure.}
The \emph{arithmetic closure} of a subgroup of $G$ is the intersection
of its finite-index overgroups in $G$. In Theorem~\ref{thm:family}
this is always $\Delta$. Indeed, any such overgroup intersects $\Delta$
in a finite-index subgroup containing $\Gamma_w$, and profinite density
forces that intersection to be $\Delta$ by the action on its cosets.
In particular the images of $\Gamma_w$ and $\Delta$ coincide modulo
every integer $q\ge 2$.

The prospect of undecidability for special linear groups was raised
by Detinko, Flannery and de Graaf, who credit C.~F.~Miller~III and
give an algorithm in the solvable case \cite[\S1]{DFG}.
For the distinction between testing arithmeticity and computing with
a group known to be arithmetic, see \cite[\S5]{DF}.
Detinko, Flannery and Hulpke compute the level of the arithmetic closure
from generators and exceptional-prime data \cite[\S3.3]{DFH1}.
They also compute the primes at which the reduction of a dense
subgroup fails to be surjective, both in even degree given a
transvection \cite[\S3.2]{DFH2} and for general dense input
\cite[\S4]{DFH3}. Our tuples include a fixed transvection. Even
supplying generators of the arithmetic closure along with the
original matrices leaves equality with the closure undecidable.

Aka, Gelander and Soifer \cite{AGS} constructed profinitely dense
free subgroups of rank at most four in $\SL_n(\Z)$ for $n\ge 3$.
Thus thin groups can already have the same images in all finite
quotients of the lattice as the lattice itself. Theorem~\ref{thm:family}
gives a computable family for which even an algorithm using the
original integer entries cannot decide equality with the common
closure. The finite quotients here are those of the ambient group.
The thin groups in our family themselves map onto $\Z$, whereas
$\Delta$ has finite abelianization.

Rivin \cite[\S6.7]{Trapdoors} mentions undecidability of a
\emph{kernel question} in $\SL_n(\Z)$ for $n\ge4$, referring to
work in preparation. The precise formulation and proof of this
assertion are not given there.

\paragraph{Idea of the proof.}
We use a Mihailova subgroup $H$ of a product $B$ of two free groups.
A word $w$ gives an element $b\in B$ such that either $b\in H$ or
the five cosets $Hb^i$, $0\le i\le4$, are distinct. We also arrange
that every homomorphism of $B$ to a finite group sends $b$ into the
image of $H$.

The geometric step is to represent $B$ in $G$ and choose five commuting
transvections $U_i$ along one line. We adjoin $b^iU_i b^{-i}$ to $H$,
using the representation implicitly. If $b\in H$, we recover all five
transvections. Together they give a lattice of shears along their
common line, and the $H$-orbit of that line supplies a basis of
six-space. If the cosets are distinct, a cyclically reduced relation
involving the new generators would give a product alternating between
nonzero powers of individual $U_i$ and nonidentity elements of $B$.
A single cone detects all such products.

Yang and Zhang also use conjugation to reduce
membership to freeness \cite[Lemma~3.3]{YZ}. There two commuting
generators lie in a separate free factor $\Z^2$, and conjugating one
of them makes the free product normal form detect nonmembership.
Here the group generated by $H$ and the unmodified transvections must
have finite index. If this group were $H*\Z^5$, it would have an
infinite abelian quotient. The cone estimate applies to powers of
each individual shear. It need not hold for arbitrary products of
the five shears, leaving room for elementary matrices in the
finite-index case.

\section{A membership problem invisible in finite quotients}\label{sec:fibre}

We write $[x,y]=xyx^{-1}y^{-1}$. Fix a finite presentation
$Q=\gp{X\mid R}$ with unsolvable word problem, by the Novikov--Boone
theorem. See \cite[\S1]{BV} for this input and the Mihailova
construction below. To control finite quotients, take
\[
 D=\gp{a,t\mid ta^2t^{-1}=a^3},\qquad z=[tat^{-1},a]\in D,
 \qquad P=Q*D.
\]
The element $z$ is nontrivial in $D$ by Britton's lemma
\cite[\S1]{Kaiser}. In the word $t a t^{-1}a t a^{-1}t^{-1}a^{-1}$,
the powers of $a$ between successive stable letters have exponents
$1,1,-1$. These lie outside $2\Z,3\Z,2\Z$, respectively, so the
word is reduced in this Baumslag--Solitar group.

In every finite quotient of $D$ the image of $z$ is trivial.
If the image of $a$ has order $d$, conjugacy of its square and cube
gives $\gcd(d,2)=\gcd(d,3)$, so both gcds are one. The images of $a^2$
and $a^3$ therefore generate the same cyclic group as the image of
$a$. The image of $t$ normalizes this cyclic group, giving the claim.

Let $F$ be free on $x_0,\ldots,x_{r-1}$, where the letters starting
at $x_2$ enumerate $X\sqcup\{a,t\}$. Let $\pi:F\to P$ kill $x_0,x_1$
and send each remaining letter to the corresponding generator. Set
\[
 B=F\times F,\qquad N=\ker\pi,\qquad
 H=\{(f,g)\in B:\pi(f)=\pi(g)\}.
\]
Take as generators of $H$ the diagonal pairs $(x_j,x_j)$ together
with the pairs $(s,1)$ for
\[
 s\in R\cup\{x_0,x_1,ta^2t^{-1}a^{-3}\}.
\]
Indeed, the listed words normally generate $N$ in $F$, so diagonal
conjugation gives $N\times\{1\}$. Now write $(f,g)=(fg^{-1},1)(g,g)$.
In particular, $H$ contains $N\times N$ and thus both copies of
$x_0$ and $x_1$ independently.

\begin{lemma}\label{lem:input}
For a word $w$ on $X^{\pm1}$, use the displayed word for $z$ to put
$b=b(w)=([w,z],1)\in B$.
If $w=1$ in $Q$ then $b\in H$. Otherwise $b^m\notin H$ for every
nonzero integer $m$. In either case, for every homomorphism
$\psi:B\to L$ with $L$ finite, $\psi(b)\in\psi(H)$.
\end{lemma}

\begin{proof}
The first two assertions follow in $Q*D$. If $w$ is nontrivial in
$Q$, its commutator with $z$ is cyclically reduced of syllable length
four and hence has infinite order. For the last assertion put
$L_1=\psi(F\times\{1\})$ and $L_0=\psi(N\times\{1\})$.
Then $L_0\trianglelefteq L_1$, and the map $f\mapsto\psi(f,1)L_0$
factors through $P$. The element $z$ dies in the finite group
$L_1/L_0$, so $\psi(b)\in L_0\subseteq\psi(H)$.
\end{proof}

\section{A uniform estimate for the direct product}\label{sec:cone}

We want a vector $v$ and a linear functional $\ell$ with $\ell(v)=0$
such that $\ell(\rho(g)v)$ controls the entire matrix $\rho(g)$ for
every $g\ne1$ in $B$. We first control a single entry for a free
group in dimension two. Squaring that entry will let us add the
contributions from the two factors without cancellation.

For $0\le j<r$ define
\[
 u_j=(j,1)\tr,\qquad f_j=(1,-j),\qquad
 A_j=I+8u_j f_j\in\SL_2(\Z).
\]
As $f_j u_j=0$, we have $A_j^m=I+8m u_j f_j$ for every $m\in\Z$.
Map $F$ to $\SL_2(\Z)$ by $x_j\mapsto A_j$.

\begin{lemma}\label{lem:entry}
If a nonidentity element of $F$ maps to
$\left(\begin{smallmatrix}a&b'\\ c&d\end{smallmatrix}\right)$, then
\[
 c\ne0,\qquad |a|,|d|\le r|c|,\qquad |b'|\le(r^2+1)|c|.
\]
In particular the representation is faithful.
\end{lemma}

\begin{proof}
Apply a reduced product of nonzero powers, with successive generators
different, to $e=(1,0)\tr$ from right to left. Just before a power
$A_j^m$ acts, suppose the current vector $(x,y)\tr$ has $y=0$ or has
ratio $x/y$ within $1/4$ of an integer $k\ne j$. Then $s=x-jy\ne0$
and $|y/s|\le4/3$. For the new vector $(x',y')\tr$,
\[
 y'=y+8ms\ne0,\qquad
 \left|\frac{x'}{y'}-j\right|=\frac1{|y/s+8m|}<\frac14.
\]
This proves the induction and gives $c\ne0$ and $|a|\le r|c|$.
The inverse gives the bound on $d$. Finally $b'c=ad-1$ and
$|c|\ge1$ give the last bound.
\end{proof}

Identify $F$ with its image. For $g=\left(\begin{smallmatrix}a&b'\\ c&d\end{smallmatrix}\right)$
use the symmetric square in the coordinates $\nu(x,y)=(x^2,xy,y^2)\tr$,
\[
 S(g)=
 \begin{pmatrix}
 a^2&2ab'&(b')^2\\
 ac&ad+b'c&b'd\\
 c^2&2cd&d^2
 \end{pmatrix}.
\]
The identity $S(g)\nu(\xi)=\nu(g\xi)$ and the spanning property of
the vectors $\nu(\xi)$ give multiplicativity, and
$\det S(g)=(\det g)^3$. With $X_i$ the coordinate rows on six-space,
put
\[
 \rho(g_1,g_2)=S(g_1)\oplus S(g_2),\qquad
 v=(1,0,0,1,0,0)\tr,\qquad \ell=X_3+X_6.
\]
Use the supremum norm on vectors and the induced operator norm on
matrices, so a row has norm equal to its absolute row sum. For $g\ne1$
in $B$ put $T=\rho(g)$ and write $c_i$ for the lower left entry of
$g_i$. Then, with $K=4(r^2+1)^2$,
\begin{equation}\label{eq:control}
 \ell(Tv)=c_1^2+c_2^2\ \ge\ K^{-1}\norm{T}.
\end{equation}
Indeed, for $g_i\ne1$ each entry of $g_i$ is bounded in absolute
value by $(r^2+1)|c_i|$ by Lemma~\ref{lem:entry}, giving
$\norm{S(g_i)}\le K c_i^2$. If one block is the identity, its norm is
one and the other block has $|c_i|\ge1$. Since $\ell(v)=0$,
\eqref{eq:control} also proves that $\rho:B\to G$ is faithful.

\subsection{Five transvections}

To obtain a whole lattice of shears along $v$ we need a basis of its
annihilator. To retain \eqref{eq:control} up to a constant we take
that basis close to $\ell$. Set
\[
 \delta=\frac1{16K},\qquad M=64K^2,\qquad
 (p_0,p_1,p_2,p_3,p_4)=(0,X_1-X_4,X_2,X_5,X_3-X_6),
\]
and define
\[
 \ell_i=\ell+\delta p_i,\qquad U_i=I+Mv\ell_i\qquad(0\le i\le4).
\]
Subtracting $\ell_0$ from the other four rows shows that the $\ell_i$
form a rational basis of the rows annihilating $v$. Each has norm at
most three. The $U_i$ are integral since $M\delta=4K$, and
$\ell_i(v)=0$ gives $\det U_i=1$ and $U_i^m=I+mMv\ell_i$.

\begin{lemma}\label{lem:cone}
Let $\mathcal C=\{s(v+u):s\in\R\setminus\{0\},\ \norm{u}\le\delta\}$.
For every $g\in B\setminus\{1\}$, every $i$, and every nonzero
$m\in\Z$, the map $U_i^m\rho(g)$ sends $\mathcal C$ into itself and
more than doubles the norm of each vector in $\mathcal C$.
\end{lemma}

\begin{proof}
Write $T=\rho(g)$ and $y=T(v+u)$. By \eqref{eq:control},
\[
 \ell_i(y)=\ell(Tv)+\delta p_i(Tv)+\ell_i(Tu)
 \ge (K^{-1}-2\delta-3\delta)\norm{T}
 \ge \frac{\norm{T}}{2K}.
\]
Since $\norm{y}\le2\norm{T}$, putting $A=mM\ell_i(y)$ gives
\[
 U_i^m T s(v+u)=sA(v+y/A),\qquad
 |A|\ge32K\norm{T},\qquad \norm{y/A}\le\delta.
\]
Both signs of $sA$ are allowed. As $\norm{T}\ge1$, the ratio of the
output norm to the input norm is at least
$32K(1-\delta)/(1+\delta)>2$.
\end{proof}

\section{The two possible groups}\label{sec:groups}

Define the fixed group and the output by
\begin{equation}\label{eq:tuple}
 \begin{aligned}
 \Delta&=\gp{\rho(H),\, U_i : 0\le i\le4},\\
 \Gamma_w&=\gp{\rho(H),\, \rho(b)^i U_i \rho(b)^{-i}:0\le i\le4}.
 \end{aligned}
\end{equation}
For $\rho(H)$ take the images of the fixed tuple in
Section~\ref{sec:fibre}. All operations use just the string $w$ and
fixed matrices. The term with $i=0$ is always $U_0$.

\subsection{Recovering elementary matrices}

We use the Tits--Vaserstein theorem in the following form
\cite[Proposition~3.18]{Benoist}. For $d\ge3$ and $n\ge1$, the subgroup
generated by all
\[
 E_{ij}(n)=I+n e_i e_j\tr,\qquad 1\le i\ne j\le d,
\]
has finite index in $\SL_d(\Z)$. Here $e_i$ are the standard basis
vectors. The issue for $\Delta$ is to recover all these directions
from shears with just one image line.

\begin{proposition}\label{prop:index}
The group $\Delta$ has finite index in $G$. If $w=1$ in $Q$, then
$\Gamma_w=\Delta$.
\end{proposition}

\begin{proof}
First $\rho(H)v$ spans $\Q^6$. For $j=0,1$, setting $s=8m$ gives
\[
 \nu(A_j^m e)-\nu(e)
 =s(2j,1,0)\tr+s^2(j^2,j,1)\tr.
\]
Each difference can be realized in either block, with zero in the
other, by subtracting $v$ from an orbit vector, since both copies of $x_j$
lie in $H$. Taking $m=1,-1$ separates the two coefficients. At $j=0$
they give the second and third directions, and the linear coefficient
at $j=1$ supplies the first.

Choose $h_1,\ldots,h_6\in H$ such that the integral matrix $C$ with
columns $\rho(h_k)v$ is invertible over $\Q$. In the resulting basis
the conjugates of the five transvections by $\rho(h_k)$ become
\[
 C^{-1}\rho(h_k)U_i\rho(h_k)^{-1}C=I+e_k\lambda_{ki},
 \qquad \lambda_{ki}=M\ell_i\rho(h_k)^{-1}C.
\]
For each fixed $k$ these rows form a rational basis of the rows
annihilating $e_k$. Multiplication of the shears adds their rows
since $\lambda_{ki}e_k=0$. Expressing all $e_j\tr$ with $j\ne k$
in this basis and clearing denominators for all $k$ gives a common
$n\ge1$ with $E_{kj}(n)\in C^{-1}\Delta C$ whenever $j\ne k$.

Consequently $\Delta$ contains a subgroup of finite index in
$CGC^{-1}$. This subgroup lies in $G\cap CGC^{-1}$ and has finite
index there. In turn $G\cap CGC^{-1}$ has finite index in $G$.
Indeed, if $g\equiv I\pmod{|\det C|}$ in $G$, the adjugate formula makes
$C^{-1}gC$ integral. This proves the index assertion even when $C$
is not unimodular.

Finally, if $w=1$ in $Q$ then $b\in H$ by Lemma~\ref{lem:input},
so in \eqref{eq:tuple} we can undo every conjugation inside $\Gamma_w$.
\end{proof}

\subsection{Separating the cyclic factors}

\begin{proposition}\label{prop:free}
If $w\ne1$ in $Q$, then $\Gamma_w$ is the free product of $\rho(H)$
and the five cyclic groups generated by the displayed conjugates in
\eqref{eq:tuple}. It has infinite index in $G$.
\end{proposition}

\begin{proof}
Consider the epimorphism
\[
 H*\gp{t_0}*\cdots *\gp{t_4}\longrightarrow\Gamma_w,\qquad
 h\longmapsto\rho(h),\quad t_i\longmapsto\rho(b)^i U_i\rho(b)^{-i},
\]
where each $t_i$ generates an infinite cyclic group. A nontrivial
element in the kernel would give a nonempty cyclically reduced word
in the kernel. One syllable is impossible by faithfulness of $\rho$
and the infinite order of each $U_i$. After cyclic rotation a longer
word has the form
\[
 \prod_{j=1}^s t_{i_j}^{m_j}h_j,\qquad
 m_j\ne0,\quad h_j\in H,\quad i_{s+1}=i_1.
\]
We insert $h_j=1$ between adjacent syllables from different cyclic
factors. Whenever $i_j=i_{j+1}$ we have $h_j\ne1$, including across
the end of the word.

Conjugating its image by $\rho(b)^{-i_1}$ gives
\[
 \prod_{j=1}^s U_{i_j}^{m_j}\rho(g_j),\qquad
 g_j=b^{-i_j}h_j b^{i_{j+1}}.
\]
Every $g_j$ is nonidentity. Otherwise $h_j=b^{i_j-i_{j+1}}$, contrary
to Lemma~\ref{lem:input} for unequal indices and cyclic reduction for
equal indices. By Lemma~\ref{lem:cone} each factor preserves
$\mathcal C$ and increases the norm there by a factor greater than two.
In particular the product moves $v$, proving injectivity.

The free product maps onto $\Z$. To see why this forces infinite
index, take any finite-index subgroup $L\le G$. Its intersections
with the elementary cyclic subgroups give a common $n\ge1$ such that
$E_{ij}(n)\in L$ for every $i\ne j$. For distinct $i,k,j$,
\[
 [E_{ik}(n),E_{kj}(n)]=E_{ij}(n^2).
\]
The Tits--Vaserstein theorem makes $[L,L]$ finite index in $G$,
so $L$ has finite abelianization.
\end{proof}

\subsection{The common closure}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:family}]
For any homomorphism $\varphi:G\to L$ to a finite group,
Lemma~\ref{lem:input} applied to $\varphi\circ\rho$ gives
\[
 \varphi(\rho(b))\in\varphi(\rho(H)).
\]
We can undo the conjugations in \eqref{eq:tuple} in this finite image,
so $\varphi(\Gamma_w)=\varphi(\Delta)$ for every $w$.

In particular apply this to the action of $G$ on $G/\Delta$, which is
finite by Proposition~\ref{prop:index}. Since $\rho(H)\le\Delta$,
$\rho(b)$ fixes the coset $\Delta$. Thus $\rho(b)\in\Delta$ and
$\Gamma_w\le\Delta$. For any finite-index normal subgroup $J$ of
$\Delta$, the kernel of the action of $G$ on $G/J$ is a finite-index
normal subgroup of $G$ contained in $J$. Equality of images modulo
this kernel gives $\Gamma_w J=\Delta$, proving profinite density in
$\Delta$.

Finally $\Delta$ contains a nonzero power of each $E_{ij}(1)$. Its
Zariski closure contains the corresponding complex one-parameter
groups by polynomial interpolation, and these generate $\SL_6(\C)$
by elimination. If an integral polynomial in the matrix entries
vanishes on $\Gamma_w$, then its value at any element of $\Delta$ is
divisible by every $q\ge2$ by equality of images modulo $q$. Hence it
vanishes on $\Delta$. The same holds for a complex polynomial by
expanding its finitely many coefficients in a basis of their
$\Q$-span. Evaluation on integral matrices separates the rational
components, to which we apply the integral case after clearing
denominators. This proves Zariski density. Propositions~\ref{prop:index}
and~\ref{prop:free} give the two alternatives.
\end{proof}

The closure $\Delta$ in this construction is proper in $G$. All $A_j$
are congruent to $I$ modulo eight, and $M$ and $M\delta$ are multiples
of eight. Thus every generator of $\Delta$ is congruent to $I$ modulo
eight. The question of deciding generation of the whole special
linear group, asked by Rivin \cite{Rivin}, is separate.

\section{Membership and certificates}

\begin{proof}[Proof of Corollary~\ref{cor:membership}]
Choose a fixed word $w_0$ nontrivial in $Q$ and put
$\Lambda=\Gamma_{w_0}$. We claim that
\[
 \Lambda\cap\rho(B)=\rho(H).
\]
Indeed, $N\times N$ is a nontrivial normal subgroup of $B$ contained
in $H$. For $g\in\Lambda\cap\rho(B)$ we therefore have
\[
 \rho(H)\cap g\rho(H)g^{-1}\ \supseteq\ \rho(N\times N)\ne1.
\]
In a free product each factor is malnormal, meaning that a conjugate
by an element outside the factor intersects it trivially. To see this, remove any final
syllable in that factor from the conjugator. If a syllable remains,
conjugating a nonidentity element of the factor gives a reduced word
containing a syllable outside it. Apply this to the factor $\rho(H)$
in Proposition~\ref{prop:free} to obtain $g\in\rho(H)$.

It follows that $\rho(b(w))\in\Lambda$ exactly when $w=1$ in $Q$.
All these targets lie in $\Delta$, as proved above.
\end{proof}

\begin{corollary}\label{cor:target}
The matrix $U_1$ is fixed. If $\Gamma_w=\Delta$, then $U_1\in\Gamma_w$.
If $\Gamma_w$ is thin, then $\Gamma_w\cap\gp{U_1}=\{1\}$.
\end{corollary}

\begin{proof}
In the thin case $\gp{U_0}$ is a free factor of $\Gamma_w$ by
Proposition~\ref{prop:free}. Its malnormality forces every element of
$\Gamma_w$ commuting with $U_0$ to lie in $\gp{U_0}$. The matrices
$U_0$ and $U_1$ commute and their cyclic groups intersect trivially
by linear independence of $\ell_0$ and $\ell_1$. The other case
follows from \eqref{eq:tuple}.
\end{proof}

Thus for any prescribed $q\ge2$ one can even use the fixed target
$U_1^q\equiv I\pmod q$.

\begin{corollary}
There is no sound and complete system of mechanically verifiable
finite certificates for thinness, even on the tuples of
Theorem~\ref{thm:family}.
\end{corollary}

\begin{proof}
Finite index is semidecidable, as noted in \cite{BIRS,ICERM}.
For a subgroup $\Gamma$ given by generators, enumerate finite lists
$r_1=I,\ldots,r_m$ in $G$ together with tables recording, for each
$i$ and each $s$ in a fixed finite symmetric generating set of $G$,
an equality $r_i s=h r_j$ with $h$ given by a word in the subgroup
generators and their inverses. Such a verified table shows by induction
on word length that the cosets $\Gamma r_i$ cover $G$. Conversely,
a full list of coset representatives for a finite-index subgroup
admits such a table. A parallel search for thinness certificates would
now decide the word problem in $Q$.
\end{proof}

\section{Higher dimensions}\label{sec:higher}

The two squares in \eqref{eq:control} can be replaced by positive even powers.
This gives the same decision obstruction in every higher dimension.

\begin{corollary}\label{cor:dimension}
For every fixed $d\ge6$, Theorems~\ref{thm:main} and~\ref{thm:family}
hold in $\SL_d(\Z)$ with Zariski closure $\SL_d(\C)$, with $F_{d-1}$
in place of $F_5$ and $d-2$ varying entries. The tuple length may
depend on $d$. Corollary~\ref{cor:membership} holds in each of these
dimensions as well.
\end{corollary}

\begin{proof}
Write $d=4+p+\epsilon$ with $p\ge2$ even and $\epsilon\in\{0,1\}$.
For $a\in\{2,p\}$, use the symmetric power $S_a$ defined by
\[
 \nu_a(x,y)=(x^a,x^{a-1}y,\ldots,y^a)\tr,\qquad
 S_a(g)\nu_a(\xi)=\nu_a(g\xi).
\]
Expansion gives integral entries and $\det S_a(g)=(\det g)^{a(a+1)/2}$,
as one sees first for diagonalizable $g$ and then by polynomial identity.
Take $S_2(g_1)\oplus S_p(g_2)$ and append a trivial one-dimensional
block if $\epsilon=1$. In each symmetric power block take the first
basis vector as the component of $v$, and use $1$ in the optional
block. Let $\ell$ sum the last coordinates of the two symmetric
power blocks.

Now $\ell(\rho(g)v)=c_1^2+c_2^p$. For a nonidentity component $g_i$
the absolute row sums of its degree-$a$ block are bounded by
$(2(r^2+1)|c_i|)^a$, by the binomial formula and Lemma~\ref{lem:entry}.
Thus \eqref{eq:control} holds with $K=(2(r^2+1))^p$, including the
possible identity blocks. In either symmetric power block, differences
of orbit vectors supported on that block include
\[
 \nu_a(A_0^m e)-\nu_a(e)=(0,8m,\ldots,(8m)^a)\tr .
\]
Taking $m=1,\ldots,a$ spans the last $a$ coordinates by the Vandermonde
determinant. The difference for $A_1$ has first coordinate $9^a-1$.
These vectors span the two blocks independently, and $v$ supplies the
remaining dimension when $\epsilon=1$.

Extend $\ell$ to a rational basis $\ell,p_1,\ldots,p_{d-2}$ of the
annihilator of $v$, scaling the added rows to have norm at most two.
Set $p_0=0$ and $\delta=1/(16K)$. Choose an integer $M\ge64K^2$
clearing the denominators of all $\ell+\delta p_i$. Lemma~\ref{lem:cone}
now applies verbatim. In \eqref{eq:tuple} take $0\le i\le d-2$.
The spanning argument gives all elementary directions, and
Lemma~\ref{lem:input} separates all $d-1$ cyclic factors. The proofs
of the common closure and the membership assertion are unchanged.
\end{proof}

\end{document}